\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb}
\usepackage[a4paper,textwidth=152mm,hcentering,top=26mm,bottom=28mm,headsep=6mm]{geometry}
\usepackage{microtype}
\AtBeginDocument{\begingroup\footnotesize\fontencoding{OT1}\selectfont\endgroup}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Complemented subspaces with a Schauder basis},
 pdfauthor={Samir Hamad},
 pdfsubject={A question of Pełczyński on complemented subspaces of Banach spaces}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\numberwithin{equation}{section}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\K}{\mathbb K}
\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\newcommand{\eps}{\varepsilon}
\newcommand{\HS}{\mathrm{HS}}
\newcommand{\norm}[1]{\left\lVert #1\right\rVert}
\DeclareMathOperator{\rank}{rank}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\ran}{ran}

\title[Complemented subspaces with a Schauder basis]
{Complemented subspaces with a Schauder basis}

\author{Samir Hamad}
\email{hamad@math.uni-kiel.de}
\date{12 December 2026}

\begin{document}
\begin{abstract}
We propose a proof that every separable infinite-dimensional
Banach space which is not isomorphic to a Hilbert space contains an
uncomplemented subspace with a Schauder basis. We first obtain large
Euclidean subspaces by averaging over disjoint blocks of coordinates
with equally many positive and negative signs. We then use the
proportional uniform approximation property to choose a single
projection which preserves a fixed proportion of a trace norm.
The argument applies over both scalar fields.
\end{abstract}
\maketitle

\section{Introduction}

Lindenstrauss and Tzafriri \cite{lt} proved that a Banach space in
which every closed subspace is complemented is isomorphic to a Hilbert
space. Pełczyński asked whether it suffices to consider subspaces
with a Schauder basis \cite[Problem~1(i), p.~1]{gmz}. We give the
argument in the following form.

\begin{theorem}\label{thm:main}
Let $X$ be a separable infinite-dimensional Banach space over
$\K=\R$ or $\C$. If every closed infinite-dimensional subspace of
$X$ with a Schauder basis is complemented in $X$, then $X$ is
isomorphic to $\ell_2(\K)$.
\end{theorem}

The converse follows by transporting orthogonal projections.
For a nonzero finite-dimensional normed space $E$ put
\[
 d(E)=\min\{\|S\|\|S^{-1}\|:S:E\longrightarrow\ell_2^{\dim E}
                \text{ is an isomorphism}\}.
\]
The minimum is attained by compactness after normalization.
The basis constant of an ordered basis is the supremum of the norms
of its partial sum projections. A projection onto $F\subset X$ is
a bounded operator from $X$ to $F$ which fixes $F$ pointwise.

In the proof of the complemented subspaces theorem one obtains
uniform bounds for projections onto finite-dimensional spaces.
Here the bounds depend on the basis constant. We use the graph
argument of Lindenstrauss and Tzafriri twice. First, on a subspace
$Y$ of finite codimension in $X$, we obtain a uniform lower $\ell_2$
estimate for finite basic sequences whose sign changes have norm
at most $100$. We use this estimate to show that $Y$ is a weak
Hilbert space.

For the second application take $E$ in a further subspace of finite
codimension and put $D=d(E)$. We write $D$ as the trace
norm of a matrix $RT$ factoring through $E$. The theorem of Johnson
and Pisier \cite{jp} allows us to choose a subspace $F$ of $E$ with
a basis of bounded constant which is also orthogonal for an optimal
Euclidean norm on $E$. The graph argument gives $d(F)\le C\sqrt D$.
We choose $F$ so that a bounded projection $Q$ onto $F$ satisfies
$\|RQT\|_1\ge c\|RT\|_1$. This gives $D\le C'\sqrt D$.

We assume throughout that $X$ satisfies the hypothesis of
Theorem~\ref{thm:main}. We write $|\cdot|$ for a Hilbert norm,
$B_Z$ for the closed unit ball of a normed space $Z$, and take inner
products linear in the first variable. All logarithms are natural.
The letters $c,C$ denote positive constants which may change from
one occurrence to the next.

\section{Projections onto graphs}

We recall the finite-codimensional argument used in the proof of
the theorem of Lindenstrauss and Tzafriri. See also
\cite[pp.~68--73]{naor}.

\begin{lemma}\label{lem:glue}
For every $K\ge1$ there are a closed subspace $Y_K$ of finite
codimension in $X$ and a constant $C_K$ such that every
finite-dimensional subspace of $Y_K$ with a basis of constant at
most $K$ is the range of a projection on $X$ of norm at most $C_K$.
\end{lemma}

\begin{proof}
Otherwise we can choose successively finite-dimensional spaces $F_j$
with such bases for which every projection from $X$ onto $F_j$ has
norm greater than $j$. After choosing $F_1,\ldots,F_j$, take a
finite set $\mathcal N_j\subset B_{X^*}$ such that
\[
 \|x\|\le 2\max_{f\in\mathcal N_j}|f(x)|
       \qquad(x\in F_1+\cdots+F_j).
\]
This follows from compactness and Hahn--Banach. Choose $F_{j+1}$
in the common kernel of the functionals in
$\mathcal N_1\cup\cdots\cup\mathcal N_j$.

On the algebraic direct sum the projections onto the first $j$
summands have norm at most two. The individual block projections
therefore have norm at most four. The partial sum projections of
the concatenated bases have norm at most $2+4K$. By density these
vectors form a Schauder basis of their closed linear span $W$.
A projection from $X$ onto $W$ followed by the block projections
would give uniformly bounded projections onto the $F_j$.
\end{proof}

Let $Y$ be an infinite-dimensional closed subspace of $X$, let
$F\subset Y$ be finite-dimensional and let $H$ be a finite-dimensional
Hilbert space. There is a contraction $J:H\to Y$ such that
\begin{equation}\label{eq:split}
 \|x\|\le 2\|x+Jh\|,\qquad |h|\le 6\|x+Jh\|
                 \qquad(x\in F,\ h\in H).
\end{equation}
Indeed, take a finite set norming $F$ up to a factor of two as above.
By Dvoretzky's theorem we may choose $J$ with range in the common
kernel of this set in $Y$ and with $\|Jh\|\ge |h|/2$.
The first inequality follows by applying the functionals to $x+Jh$.
The second follows from $\|Jh\|\le\|x+Jh\|+\|x\|$.

\begin{lemma}\label{lem:graph}
Let $B\ge1$, let $F$ be a nonzero finite-dimensional subspace of
$Y_{8B}$ and let $S:F\to H$ be an isomorphism onto a Hilbert space.
If the same ordered basis of $F$ has constant at most $B$ for
$\|\cdot\|$ and for $|S\cdot|$, then
\begin{equation}\label{eq:graph}
                 d(F)\le A_B\sqrt{\|S\|\|S^{-1}\|},
\end{equation}
where $A_B$ depends only on $C_{8B}$.
\end{lemma}

\begin{proof}
Put $D=\|S\|\|S^{-1}\|$ and rescale $S$ so that
$\|S\|=\|S^{-1}\|=\sqrt D$. Choose $J$ by \eqref{eq:split} in
$Y_{8B}$. For each partial sum projection $P_j$ we have
\[
 \|P_jx+JSP_jx\|\le B(\|x\|+|Sx|)\le8B\|x+JSx\|.
\]
Thus $G=\{x+JSx:x\in F\}$ has a basis of constant at most $8B$.
By Lemma~\ref{lem:glue} there is a projection $P:X\to G$ with
$\|P\|\le C_{8B}=C$. Write
\[
       P(x+Jh)=w+JSw,\qquad w=Ux+Vh .
\]
By \eqref{eq:split} the representation is unique. Since $P$ fixes
$G$, we have $U+VS=I_F$. Applying \eqref{eq:split} to $Px$ and
$PJh$ gives $\|SU\|\le6C$ and $\|V\|\le2C$.
The maps
\[
 x\longmapsto (SUx,Sx/\sqrt D),\qquad
 (u,v)\longmapsto S^{-1}u+\sqrt D\,Vv
\]
factor $I_F$ through $H\oplus_2 H$. Their norms are at most
$6C+1$ and $(1+2C)\sqrt D$, respectively. The first map is an
isomorphism onto its range, which proves \eqref{eq:graph}.
\end{proof}

Fix $B=100$ and put $Y=Y_{800}$. Suppose $(z_i)_{i=1}^m$ is a
basis of its span $F\subset Y$ and the maps
$D_\eps z_i=\eps_i z_i$ have norm at most $B$ for every choice of
signs $\eps_i=\pm1$. We claim that
\begin{equation}\label{eq:uncond}
 \norm{\sum_i a_i z_i}\ge
 c_0\left(\sum_i|a_i|^2\|z_i\|^2\right)^{1/2}
                  \qquad(a_i\in\K)
\end{equation}
for a fixed $c_0>0$. Choose a Hilbert norm with
$\|x\|\le |x|\le d(F)\|x\|$ and put
$|x|_0^2=\E_\eps|D_\eps x|^2$, where the signs are independent
and symmetric. The basis is orthogonal for $|\cdot|_0$ and
\[
 B^{-1}\|x\|\le |x|_0\le B d(F)\|x\|.
\]
Each partial sum projection is of the form $(I_F+D_\eps)/2$.
Applying Lemma~\ref{lem:graph} to the identity from $F$ to
$(F,|\cdot|_0)$ gives $d(F)\le A_B B\sqrt{d(F)}$.
Hence $d(F)\le(A_B B)^2$. Now \eqref{eq:uncond} follows from
$|\sum_i a_i z_i|_0^2=\sum_i|a_i|^2|z_i|_0^2$.

\section{Random blocks}

Let $T:\ell_2^N\to Z$ be a contraction into a Banach space. Put
\begin{equation}\label{eq:k}
 L=\log(2N),\qquad k=k(N)=2\lceil L^{12}/2\rceil,\qquad
 m=\lfloor N/k\rfloor .
\end{equation}
We take $N$ large enough that $k\le N/2$. Let
$v_1,\ldots,v_m$ have disjoint supports of size $k$, each vector
having $k/2$ coordinates equal to $1/\sqrt k$ and $k/2$ equal to
$-1/\sqrt k$. Apply the same uniform random permutation of the $N$
coordinates to all these vectors. Denote the resulting vectors by
$Ve_1,\ldots,Ve_m$ and put
\[
                         M(a)=\E\|TVa\|.
\]
Thus $V:\ell_2^m\to\ell_2^N$ is an isometry and the seminorm $M$
is invariant under permutations and changes of signs of the
coefficients.

\begin{lemma}\label{lem:blocks}
For some realization of $V$,
\begin{equation}\label{eq:uniform}
       \big|\,\|TVa\|-M(a)\,\big|\le \frac C{L}|a|
                             \qquad(a\in\K^m),
\end{equation}
where $C$ is an absolute constant.
\end{lemma}

\begin{proof}
We use Talagrand's convex distance inequality on the symmetric group
in the form of \cite[Proposition~1.7]{ss}. For a uniform permutation
$\pi$ of $d$ objects and a nonempty set $\mathcal A$ of permutations,
\[
 \Prob(\mathcal A)\,\E\exp\big(d_T(\pi,\mathcal A)^2/144\big)\le1,
 \qquad
 d_T(\pi,\mathcal A)=
 \sup_{|w|\le1}\inf_{\sigma\in\mathcal A}
       \sum_{i:\,\pi(i)\ne\sigma(i)}|w_i|.
\]
Here $\pi(i)$ denotes the object occupying position $i$.
Suppose that for every $\pi$ there are nonnegative weights
$w_i(\pi)$ with $\sum_i w_i(\pi)^2\le1$ such that a real function
$h$ satisfies
\begin{equation}\label{eq:weights}
 h(\pi)-h(\sigma)\le b\sum_{i:\,\pi(i)\ne\sigma(i)} w_i(\pi)
                     \qquad\text{for all }\sigma .
\end{equation}
Then
\begin{equation}\label{eq:conc}
       \Prob\{|h-\E h|>t\}\le C\exp(-ct^2/b^2).
\end{equation}
Indeed, for a median $u$ use $\mathcal A=\{h\le u\}$ to estimate
the upper tail. For the lower tail take $\mathcal A=\{h\le u-t\}$.
If this set is nonempty, $d_T(\pi,\mathcal A)\ge t/b$ on
$\{h\ge u\}$, which has probability at least $1/2$. Integration
gives $|\E h-u|\le Cb$.

Fix $|a|\le1$ and order the blocks by decreasing $|a_j|$, breaking
ties by index. Regard the $N$ original coordinates as distinct
objects, including the $N-mk$ unused ones. Reveal the positions
of the objects in the first block, then in the next block, then in
the next two blocks, and so on. Let $M_r(a)$ be the conditional mean
of $\|TVa\|$ after revealing the first $r$ blocks in this order.
Thus $M_0(a)=M(a)$ and $M_m(a)=\|TVa\|$.

Consider a step from $r$ to $s=\min(2r,m)$, or from $0$ to $1$,
and put $p=\max(1,r)$. Conditional on the first $r$ blocks, the
remaining permutation is uniform. Every unrevealed entry of $Va$
has modulus at most $1/\sqrt{kp}$, since the $(r+1)$st largest
coefficient has modulus at most $1/\sqrt{r+1}$.

We verify \eqref{eq:weights} for $h=M_s(a)$ on this remaining
permutation, with $b=2/\sqrt{kp}$. Given two permutations $\pi$
and $\sigma$, keep the positions of the newly revealed objects in
each and complete both assignments at random. To couple the two
completions, choose a bijection of their free position sets fixing
the intersection pointwise. Transfer a uniform assignment on the
first set to the second by this bijection. Both marginals are the
required conditional laws.

Let $u,v$ be the resulting coefficient vectors in $\K^N$. They
agree at all positions at which $\pi$ and $\sigma$ agree and on the
first $r$ blocks. At the other positions $|u_i-v_i|\le2/\sqrt{kp}$.
For each $u$ fix $f_u\in B_{Z^*}$ with $f_u(Tu)=\|Tu\|$. Then
\[
 \|Tu\|-\|Tv\|
 \le\operatorname{Re} f_u(T(u-v))
 \le\frac{2}{\sqrt{kp}}\sum_{i:\,\pi(i)\ne\sigma(i)}|f_u(Te_i)|.
\]
On taking expectations we obtain \eqref{eq:weights} with
$w_i(\pi)=\E_u|f_u(Te_i)|$. These weights are independent of
$\sigma$, since the law of the first completion depends only on
the positions fixed by $\pi$. Their Euclidean norm is at most one
by $\|T\|\le1$. The conditional mean of $M_s(a)$ is $M_r(a)$.
Thus \eqref{eq:conc}, followed by integration over the first $r$
blocks, gives
\begin{equation}\label{eq:step}
 \Prob\{|M_s(a)-M_r(a)|>t\}\le C\exp(-ckpt^2).
\end{equation}

It remains to make \eqref{eq:step} uniform in $a$. Put $\tau=L^{-2}$.
For a fixed ordered list of the first $s$ indices, both conditional
means are $1$-Lipschitz in $a$, since $V$ is an isometry. Both
are unchanged by permuting the coefficients after the first $s$
indices, since the corresponding blocks are still exchangeable.

Record the first $s$ indices in order and round the real and
imaginary parts of their coefficients to a mesh of width
$\tau/\sqrt m$. For the remaining coefficients put all moduli
below $\tau/\sqrt m$ in one class. For the others use intervals
of moduli with successive endpoints in ratio $1+\tau$ and divide
the circle into $\lceil 2\pi/\tau\rceil$ equal arcs for the arguments.
There are $O(L^3)$ intervals and $O(L^2)$ arcs. Over $\R$ the two
signs suffice.
For this part of the vector record only the number of coefficients
in each class. The number of records is at most
\[
 m^s(1+C\sqrt m/\tau)^{2s}(m+1)^{CL^5}
                 \le \exp\big(C'(pL+L^6)\big).
\]

Choose one vector in the unit ball for each nonempty record.
Two vectors with the same record are within $C\tau$ of one another
in Euclidean norm after permuting the last $m-s$ entries of one of
them. Indeed, the absolute errors in the rounded and small entries
are at most $C\tau/\sqrt m$, and the errors in the other entries
are at most $C\tau$ times their moduli. In making this comparison
we keep the two lists of revealed indices fixed, even if a tie
would be resolved differently after the permutation. Thus the
increments $M_s-M_r$ differ by at most $2C\tau$.

With $t=\tau$ the exponent in \eqref{eq:step} is at least $cpL^8$.
Summing the probabilities over the representatives and the $O(L)$
steps gives $o(1)$. For one realization all increments are therefore
$O(L^{-2})$ on the unit ball. Summing them and using homogeneity
proves \eqref{eq:uniform}.
\end{proof}

\section{A lower estimate for sums of signs}

For a contraction $T:\ell_2^n\to Y$ and $1\le t\le n$ put
\[
 q_T(t)=\E_{I,\eps}\norm{\frac1{\sqrt t}
                              \sum_{i\in I}\eps_iTe_i},
\]
where $I$ is uniform among the $t$-element subsets of
$\{1,\ldots,n\}$ and the signs are independent of one another
and of $I$.

\begin{lemma}\label{lem:transfer}
There are $c>0$ and $e_N\to0$, independent of $T$ and $n$, such
that for all sufficiently large $N\le n$,
\begin{equation}\label{eq:pass}
                 q_T(N)\ge c\,q_T(k(N))-e_N .
\end{equation}
\end{lemma}

\begin{proof}
First suppose $N=n$. Choose $V$ as in Lemma~\ref{lem:blocks} and
put $\eta=C/L$ as in \eqref{eq:uniform}. Apply \eqref{eq:split} in
$Y$ to $F=\ran(TV)$ and $H=\ell_2^m$. For $Za=TVa+\eta Ja$ we have
\[
 \|Za\|\le M(a)+2\eta|a|\le\|TVa\|+3\eta|a|\le20\|Za\|.
\]
Since $M(a)+2\eta|a|$ is invariant under changes of signs, the
columns of $Z$ are linearly independent and their sign changes have norm
at most $20$. Also $M(e_j)\le\|TVe_j\|+\eta\le8\|Ze_j\|$.
For $a_*=(1,\ldots,1)/\sqrt m$, \eqref{eq:uncond} gives
\[
 M(a_*)+2\eta\ge\|Za_*\|\ge
 c_0\left(\frac1m\sum_{j=1}^m\|Ze_j\|^2\right)^{1/2}
 \ge(c_0/8)M(e_1).
\]
By permutation invariance, $M(a_*)$ and $M(e_1)$ are the averages
over $mk$ and $k$ positions, respectively, with equally many signs
of each kind.

For even $t$ this last restriction changes $q_T(t)$ by at most
$2t^{-1/4}$. Indeed, starting with independent signs, reverse a
uniform subset of the majority signs until the numbers agree.
The new signs are uniform among the balanced choices by symmetry.
If $D_t$ is the number of reversals, then
$\E D_t=\frac12\E|\sum_{i=1}^t\eps_i|\le\sqrt t/2$. The mean
change in norm is at most $2\E\sqrt{D_t/t}$ since $T$ is a
contraction.

Averaging over the unused signs gives
$q_T(N)\ge\sqrt{mk/N}\,q_T(mk)$. As $N-mk<k=o(N)$, we may take
\[
 c=c_0/16,\qquad
 e_N=2\eta+2(mk)^{-1/4}+(c_0/4)k^{-1/4}.
\]
For $N\le n$ apply the result to the restriction of $T$ to a uniform
$N$-element subset and average. A uniform $k$-element subset of
this set is uniform among all $k$-element subsets of
$\{1,\ldots,n\}$.
\end{proof}

\begin{proposition}\label{prop:lower}
For each $0<b\le1$ there is a $\gamma_b>0$ such that
$q_T(n)\ge\gamma_b$ for every contraction $T:\ell_2^n\to Y$
with $\min_i\|Te_i\|\ge b$.
\end{proposition}

\begin{proof}
Applying \eqref{eq:pass} twice gives
\[
 q_T(n)\ge c^2 q_T(t)-o(1),\qquad
 t=k(k(n))=O((\log\log n)^{12})=o(\log n).
\]
Choose $t$ distinct columns $x_1,\ldots,x_t$ in random order.
Fix a nonempty $A\subset\{1,\ldots,t\}$ and condition on the
indices of the columns in $A$. Take at most $5^{2t}$ functionals
in $B_{Y^*}$ norming their span up to a factor of two. This follows
by taking a $1/2$-net of the unit sphere in real dimension at most
$2t$ and applying Hahn--Banach. For each of these functionals,
\[
 \E\left(\sum_{j\notin A}|f(x_j)|^2\,\bigg|\,
          \text{indices in }A\right)\le\frac{t}{n-t},
\]
since $\sum_{i=1}^n|f(Te_i)|^2\le1$.

Put $\theta=b/8$. By Markov's inequality at level $\theta^2/t$,
the probability that any such sum exceeds $\theta^2/t$ for any
$A$ is at most
\[
                 \frac{2^t5^{2t}t^2}{\theta^2(n-t)}=o(1).
\]
On the complementary event, for every $A$ and $a\in\K^t$,
\[
 \norm{\sum_j a_jx_j}\ge\frac12\norm{\sum_{j\in A}a_jx_j}
                              -\frac{\theta}{\sqrt t}|a|.
\]
Taking $A$ to consist of an index at which $|a_j|$ is largest
gives the lower bound $3b|a|/(8\sqrt t)$ for the left hand side.
Thus the columns are linearly independent and the error is at most
one third of the left hand side. The coordinate projections have
norm at most $8/3$, so the sign changes have norm at most
$2(8/3)+1<100$. By \eqref{eq:uncond} we have
$q_T(t)\ge(1-o(1))c_0 b$. For the finitely many remaining $n$ use
$q_T(n)\ge b/\sqrt n$, obtained by averaging over all signs but one.
\end{proof}

\section{Euclidean subspaces and finite rank operators}

\begin{proposition}\label{prop:wh}
There is a $\delta>0$ such that every $d$-dimensional subspace
$E$ of $Y$, $d\ge1$, contains a subspace $G$ satisfying
\begin{equation}\label{eq:wh}
 \dim G\ge\delta d,\qquad d(G)\le2,\qquad
 \|P\|\le C_{800}\quad\text{for some projection }P:Y\to G .
\end{equation}
\end{proposition}

\begin{proof}
Choose the Euclidean norm $|\cdot|$ whose unit ball is the
ellipsoid of largest volume in $B_E$. Thus $\|x\|\le |x|$.
By John's theorem \cite[Theorem~3.1]{ball} there is a probability
measure on the contact points $u$, $|u|=\|u\|=1$, for which
\begin{equation}\label{eq:john}
                     \E|\langle x,u\rangle|^2=|x|^2/d .
\end{equation}
Over $\C$ the real ellipsoid is invariant under multiplication by
$i$ by uniqueness, so its norm is Hermitian. Apply the real formula
in dimension $2d$ to $x$ and $ix$ and add the two identities.
At every contact point a norming functional has Euclidean norm
at most one and takes the value one at $u$. Hence
$\|x\|\ge|\langle x,u\rangle|$.

For $d\ge2$ put $n=\lfloor d/2\rfloor$. By the Dvoretzky--Rogers
argument we can choose orthonormal vectors $u_1,\ldots,u_n$ with
$\|u_j\|\ge1/\sqrt2$. Indeed, let $Q$ be the orthogonal projection
onto the orthogonal complement of the vectors already chosen.
By \eqref{eq:john}, $\E|Qu|^2=\rank(Q)/d\ge1/2$. Choose a contact
point with $|Qu|\ge1/\sqrt2$ and set $u_j=Qu/|Qu|$. Then
$\|u_j\|\ge|\langle u_j,u\rangle|=|Qu|$.

Put $Te_j=u_j$. For a real standard Gaussian vector $g$, conditioning
on its signs and applying Jensen's inequality gives
\[
 \E\|Tg\|\ge \E|g_1|\sqrt n\,q_T(n)\ge c\sqrt n
\]
by Proposition~\ref{prop:lower}. Over $\C$ take
$g=(g'+ig'')/\sqrt2$ with $g',g''$ independent real standard
Gaussian vectors. Averaging over $g''$ gives the same estimate up
to a factor $1/\sqrt2$. Since the length and direction of $g$ are
independent and $\E|g|\le\sqrt n$, the mean $M$ of $\|Tz\|$ on
the Euclidean unit sphere is bounded below by a positive constant.

We apply Milman's form of Dvoretzky's theorem
\cite[Theorem~23]{naor}. For completeness, let
$J:\ell_2^s\to\ell_2^n$ be a random isometry obtained from Haar
measure on the orthogonal or unitary group. For fixed $|z|=1$,
concentration on the sphere and $\|T\|\le1$ give
\[
 \Prob\{|\|TJz\|-M|>M/8\}\le C\exp(-cnM^2).
\]
A net of mesh $M/8$ in the unit sphere of $\ell_2^s$ has at most
$(1+16/M)^{2s}$ points. For $s$ a sufficiently small fixed
proportion of $n$ and $n$ large, there is a $J$ such that
$3M/4\le\|TJz\|\le5M/4$ for every $|z|=1$. Take $G=\ran(TJ)$.
For small $d$ take a line and decrease $\delta$ if necessary.
In either case $G$ has a basis of constant at most two. The last
assertion of \eqref{eq:wh} follows from Lemma~\ref{lem:glue} by
restricting the projection to $Y$.
\end{proof}

By \eqref{eq:wh}, $Y$ is a weak Hilbert space in the sense of
Pisier \cite{pisier}. See also \cite[p.~2, comment~5]{gmz}.
We will use the theorem of Johnson and Pisier \cite{jp} in the
following form. There is an $A\ge1$ such that for each
finite-dimensional $W\subset Y$ there is an operator $L_W:Y\to Y$
with
\begin{equation}\label{eq:uap}
 L_W|_W=I_W,\qquad \|L_W\|\le A,\qquad \rank L_W\le A\dim W .
\end{equation}
We will use only these three properties of $L_W$.

We verify directly the determinant condition in \cite[p.~2 of the
preprint]{jp} and include the reduction to complex scalars.
For a matrix $M$ write $s_1(M)\ge s_2(M)\ge\cdots$ for its singular
values, $\|M\|_1=\sum_i s_i(M)$ and
$\|M\|_{\HS}=(\sum_i s_i(M)^2)^{1/2}$. If $T:\ell_2^p\to Z$ has
columns $x_i$, $R:Z\to\ell_2^q$ has rows $f_j$ and $P:Z\to G$
is a projection onto a nonzero finite-dimensional subspace, then
\begin{equation}\label{eq:tracebound}
 \|RPT\|_1\le d(G)\|P\|
  \left(\sum_i\|x_i\|^2\right)^{1/2}
  \left(\sum_j\|f_j\|^2\right)^{1/2}.
\end{equation}
Indeed, choose $S:G\to\ell_2^{\dim G}$ with
$\|S\|\|S^{-1}\|=d(G)$. In
\[
       \|RPT\|_1\le\|(R|_G)S^{-1}\|_{\HS}\|SPT\|_{\HS}
\]
estimate the first factor by its rows and the second by its columns.

Take $Z=Y$, $p=q=n$, $x_i\in B_Y$, $f_j\in B_{Y^*}$ and $M=RT$.
We may suppose $M$ invertible. Let $H_k$ be the span of the first
$k$ right singular vectors of $M$. By \eqref{eq:wh} choose
$G\subset T(H_k)$ and $P:Y\to G$ with $\dim G\ge\delta k$,
$d(G)\le2$ and $\|P\|\le C_{800}$. On $H_k\cap T^{-1}(G)$ the
matrices $RPT$ and $M$ agree. This space has dimension $\dim G$
since $T$ is injective. The min--max principle and
\eqref{eq:tracebound} give
\[
       \delta k\,s_k(M)\le\|RPT\|_1\le 2C_{800}n .
\]
Multiplying over $k$ and using $n!\ge(n/e)^n$ gives
\begin{equation}\label{eq:det}
                    |\det M|\le(2e C_{800}/\delta)^n .
\end{equation}
Here the projections may depend on $k$.

For real $Y$ equip its complexification with the norm
\[
 \|x+iy\|_{\C}=\sup_{\theta\in\R}\|x\cos\theta-y\sin\theta\|.
\]
The real and imaginary parts of a vector in its unit ball belong
to $B_Y$. The real and imaginary parts of the restriction to $Y$
of a complex functional of norm at most one belong to $B_{Y^*}$.
Expanding the determinant first in the columns and then in the
rows gives at most $4^n$ terms, each bounded in modulus by
\eqref{eq:det}. Thus the complex space satisfies the determinant
condition as well. Apply the main theorem of \cite{jp} to $W+iW$.
Taking the real part of the resulting operator on $Y$ preserves
its action on $W$, does not increase its norm and at most doubles
its rank. This proves \eqref{eq:uap} over both fields.

\section{The Euclidean distance as a trace norm}

\begin{lemma}\label{lem:trace}
Let $E$ be a nonzero finite-dimensional normed space. There are
operators $T:\ell_2^p\to E$ and $R:E\to\ell_2^q$ with
\begin{equation}\label{eq:witness}
 \sum_i\|Te_i\|^2=\sum_j\|f_j\|^2=1,\qquad
                   \|RT\|_1=d(E),
\end{equation}
where $f_j$ are the rows of $R$.
\end{lemma}

\begin{proof}
Put $D=d(E)$ and choose an optimal Euclidean norm
$|x|\le\|x\|\le D|x|$. On the sphere $|x|=1$ let $U$ and $V$ be
the sets on which $\|x\|$ equals $1$ and $D$, respectively.
We claim that the convex hulls of $\{xx^*:x\in U\}$ and
$\{yy^*:y\in V\}$ intersect.

Otherwise, strict separation in the real space of self-adjoint
matrices gives a self-adjoint $B$ such that
\[
  \langle Bx,x\rangle<0\quad(x\in U),\qquad
  \langle By,y\rangle>0\quad(y\in V).
\]
Here we have subtracted a scalar multiple of the identity since
all the rank one matrices have trace one. For small $t>0$ the
quadratic form $|z|_t^2=|z|^2+t\langle Bz,z\rangle$ is positive
definite. The minimum of $\|z\|/|z|_t$ on $|z|=1$ is greater than
one and its maximum is less than $D$. Indeed, the strict signs
give the respective inequalities in neighborhoods of $U$ and $V$,
and uniform convergence gives them on the compact complements.
This contradicts the choice of $|\cdot|$.

We may thus choose $x_i\in U$, $y_j\in V$ and probability weights
$\alpha_i,\beta_j$ such that
\[
 H=\sum_i\alpha_i x_i x_i^*=\sum_j\beta_j y_j y_j^*,
                       \qquad \tr H=1 .
\]
Let $U_0,V_0$ have columns $\sqrt{\alpha_i}x_i$ and
$\sqrt{\beta_j}y_j$, respectively, in the chosen coordinates.
Put $T=U_0$ and $R=DV_0^*$. A norming functional at $y_j$ has
Euclidean norm at most $D$ and takes the value $D$ at $y_j$.
Equality in Cauchy--Schwarz shows that it is
$D\langle\cdot,y_j\rangle$. This proves the two normalizations
in \eqref{eq:witness}.

Since $U_0U_0^*=V_0V_0^*=H$, the nonzero eigenvalues of
$(V_0^*U_0)^*(V_0^*U_0)=U_0^*HU_0$ are those of
$H^{1/2}U_0U_0^*H^{1/2}=H^2$, with multiplicities. Hence
$\|V_0^*U_0\|_1=\tr H=1$.
\end{proof}

\section{Proof of Theorem~\ref{thm:main}}

Fix $\delta\in(0,1]$ and $A\ge1$ as in \eqref{eq:wh} and
\eqref{eq:uap}. Put $B_1=5A$ and
\[
                         Y'=Y\cap Y_{8B_1}.
\]
It suffices to bound $d(E)$ uniformly for nonzero finite-dimensional
$E\subset Y'$. Fix such an $E$, put $D=d(E)$ and take
$|\cdot|,T,R$ as in the proof of Lemma~\ref{lem:trace}. Write
$M=RT$ and $r=\rank M$. By \eqref{eq:tracebound}, every projection
$Q$ from $E$ onto a nonzero subspace $F$ satisfies
\begin{equation}\label{eq:upper}
                      \|RQT\|_1\le\|Q\|d(F).
\end{equation}
In the proof of \eqref{eq:det} we used a different projection for
each singular value. We now choose $F$ so that a single projection
suffices for all of them.

Choose an integer $b\ge4$ large enough that
\[
       \frac1{b-1}+\frac{Ab}{(b-1)^2}\le\frac\delta2,
                       \qquad \frac{\delta b}2\ge4 .
\]
Put $\rho=\delta/2$, $k_j=b^j$ and let $J$ be the largest integer
with $k_J\le r$. Fix right singular vectors of $M$ in order of
decreasing singular values. For $0\le j\le J$ let $H_j$ be the span
of the first $k_j$ of them. Then
\[
 |Mu|\ge s_{k_j}(M)|u|\quad(u\in H_j),\qquad \dim T(H_j)=k_j.
\]
By \eqref{eq:wh} choose $G_j\subset T(H_j)$ with
$\dim G_j\ge\delta k_j$ and $d(G_j)\le2$.

Starting with $W_{-1}=\{0\}$, define successively
\[
 F_j=G_j\cap W_{j-1}^{\perp}\cap\bigcap_{i<j}\ker L_i,\qquad
 W_j=W_{j-1}+F_j,\qquad L_j=L_{W_j},
\]
where orthogonality is taken in $E$ for $|\cdot|$ and $L_{W_j}$
is given by \eqref{eq:uap}. Since
$\dim W_i\le\sum_{\ell=0}^i b^\ell$, we have
\[
 \dim W_{j-1}+\sum_{i<j}\rank L_i
 \le k_j\left(\frac1{b-1}+\frac{Ab}{(b-1)^2}\right)
 \le\rho k_j .
\]
Consequently $\dim F_j\ge\rho k_j$ and $d(F_j)\le2$.

Put $F=W_J$. Each $L_i$ fixes $W_i$ and vanishes on all later
blocks. Thus its restriction to $F$ is the partial sum projection
onto $W_i$, even though $L_i$ need not map $E$ into $E$.
These projections have norm at most $A$, and the individual block
projections have norm at most $2A$.

On $F_j$ choose a Hilbert norm of distortion at most two with
respect to the original norm. Diagonalizing its quadratic form
relative to $|\cdot|$ gives a basis orthogonal for both Hilbert
norms. Its partial sum projections on $F_j$ have norm at most two
in the original norm. The concatenated basis of $F$ is therefore
orthogonal for $|\cdot|$ and has basis constant at most
$A+2(2A)=B_1$ in the original norm. The distortion of $|\cdot|$
on $F$ is at most $D$. By Lemmas~\ref{lem:glue} and~\ref{lem:graph},
applied in $Y_{8B_1}$, there is a projection $Q:E\to F$ with
\begin{equation}\label{eq:final}
            \|Q\|\le C_{8B_1},\qquad d(F)\le A_{B_1}\sqrt D .
\end{equation}

On $H_j\cap T^{-1}(F_j)$ we have $RQT=M$. Since $T$ is injective
on $H_j$ and $F_j\subset T(H_j)$, this intersection has dimension
$\dim F_j\ge\rho k_j$. By the min--max principle,
\[
           s_{h_j}(RQT)\ge s_{k_j}(M),\qquad
           h_j=\lceil\rho k_j\rceil .
\]
Set $h_{-1}=0$. For $j\ge1$ we have $\rho k_j\ge4$, so
\[
       h_j-h_{j-1}\ge \rho k_j(1-1/b)-1\ge \rho k_j/2 .
\]
The same lower bound holds for $j=0$ since $h_0=1$. Hence
\begin{align*}
 \|RQT\|_1
 &\ge\sum_{j=0}^J(h_j-h_{j-1})s_{h_j}(RQT)
 \ge \frac{\rho}{2}\sum_{j=0}^J k_j s_{k_j}(M),\\
 \|M\|_1
 &=\sum_{j=0}^J\sum_{\ell=k_j}^{\min(bk_j-1,r)}s_\ell(M)
 \le b\sum_{j=0}^J k_j s_{k_j}(M).
\end{align*}
Combining \eqref{eq:witness}, \eqref{eq:upper} and \eqref{eq:final},
we obtain
\[
 D\le\frac{2b}{\rho}\|RQT\|_1
      \le\frac{2b}{\rho}C_{8B_1}A_{B_1}\sqrt D .
\]
All constants on the right were fixed independently of $E$.

Thus $d(E)\le D_0$ for every finite-dimensional $E\subset Y'$ of
positive dimension. Take an increasing sequence of such spaces with
dense union in $Y'$ and on each choose an inner product whose norm
lies between $\|\cdot\|$ and $D_0\|\cdot\|$. By compactness on each
fixed space and a diagonal argument, a subsequence of the forms
converges on the union. The limiting inner product satisfies the
same bounds and extends to $Y'$. As $Y'$ has finite codimension
in $X$, adjoining a finite-dimensional complement gives an equivalent
Hilbert norm on $X$. Separability and infinite dimensionality now
give $X\simeq\ell_2(\K)$.\qed

\section*{Acknowledgments}

The original draft was generated exclusively by GPT-Astra 6.3
in response to a request to solve Problem~1(i) of \cite{gmz}.
The manuscript has so far undergone almost no human revision, and
the arguments have not been subjected to systematic independent
verification.

\end{document}